\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt,headsep=8mm,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.91]{helvet}
\usepackage{microtype}
\usepackage{booktabs,tabularx,enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{fancyhdr,titlesec}
\usepackage{placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E44}
\definecolor{accent}{HTML}{006B68}
\definecolor{rust}{HTML}{9F4219}
\definecolor{muted}{HTML}{465D6A}
\definecolor{light}{HTML}{D4E7E5}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
 pdftitle={A Tight 4/3-Approximation for Minimum-Cost Forests with Downward-Monotone Demands},
 pdfauthor={Runtao Xie},pdfsubject={Approximation algorithms for constrained forests},
 pdfkeywords={constrained forest, tree partitioning, weighted set packing, matching},
 bookmarksnumbered=true}
\title{A Tight \(4/3\)-Approximation for Minimum-Cost Forests with Downward-Monotone Demands}
\author{Runtao Xie}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\fontsize{18.4}{23.3}\selectfont\bfseries\color{ink}\@title\par}
  \vspace{.62em}
  {\large\bfseries\@author\par}
  \vspace{.15em}
  {\small School of Mathematics and Statistics, Yunnan University\par}
  {\small\href{mailto:xieruntao7@163.com}{\nolinkurl{xieruntao7@163.com}}\par}
  \end{center}}
\makeatother
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.2em}%
 \setlength{\rightmargin}{1.2em}\setlength{\topsep}{.4em}}%
 \item[]\small\noindent\textbf{Abstract.}\enspace}{\end{list}}
\newcommand{\shorttitle}{Minimum-cost forests with downward-monotone demands}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\sffamily\small\thepage}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection}}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .5ex minus .3ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.65ex plus .4ex minus .2ex}{.65ex}
\setlist{topsep=.45em,itemsep=.25em,parsep=0pt,leftmargin=1.75em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\Small}{\mathcal S}
\newcommand{\trees}{\mathcal T}
\newcommand{\Mark}{\mathcal M}
\newcommand{\FP}{F_{\mathrm P}}
\newcommand{\FM}{F_{\mathrm M}}
\newcommand{\UP}{U_{\mathrm P}}
\newcommand{\UM}{U_{\mathrm M}}
\newcommand{\order}{\prec}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\newcommand{\fref}[1]{Figure~\ref{#1}}
\newcommand{\stephead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\mainrule}{\noindent{\color{accent}\rule{\linewidth}{.6pt}}\par}
\begin{document}
\maketitle
\begin{abstract}
Given an undirected graph with nonnegative rational edge costs, we seek
a minimum-cost spanning forest whose components belong to a prescribed
upward-closed family of vertex sets. We give a deterministic polynomial-time
\(4/3\)-approximation when membership can be tested in polynomial time.
This improves the \(3/2\) guarantee of Cou\"etoux, Davis, and Williamson.
For any feasible comparison forest of cost \(C\), let \(D\) be the sum
of the second-largest edge costs in its component trees, padding with
zeros. Our algorithm constructs two forests. Weighted matching gives a
cost bound of \(C+D\). Weighted three-set packing gives a bound of
\((3C-D)/2\) by assigning the savings from one or two edges to at most
three representatives. We return the cheaper forest. On a family of connected
eight-vertex graphs with distinct positive integer costs and a minimum
component size of four, the ratio approaches \(4/3\) even with exact packing.
\end{abstract}
\begin{list}{}{\setlength{\leftmargin}{1.2em}\setlength{\rightmargin}{1.2em}
 \setlength{\topsep}{.4em}}\item[]\small
\end{list}
\smallskip
\mainrule

\section{Introduction}\label{sec:intro}

A network operator may require each connected region to serve at least
\(k\) locations. Connecting every location to a single network satisfies
the requirement but can waste expensive links between regions that
already meet it. This trade-off leads to the constrained forest problem.
The cardinality version is also called \emph{lower capacitated tree
partitioning}. For \(k=2\) it is equivalent in optimum cost to minimum-cost
edge cover. For \(k=|V|\) it is the minimum spanning tree problem.
For each fixed \(k\ge3\) it is APX-hard
\citep{Bazgan}. The same question arises when a region qualifies by
meeting several requirements, provided that adding locations preserves
feasibility.

Let \(G=(V,E)\) be a finite undirected graph with \(V\ne\varnothing\)
and nonnegative rational edge costs \(c_e\). Parallel edges are allowed.
We discard loops.
Write \(c(X)=\sum_{e\in X}c_e\) for \(X\subseteq E\).
A binary demand \(h\) on nonempty subsets of \(V\) is
\emph{downward-monotone} if
\[
 h(S)=1,\quad \varnothing\ne A\subseteq S
                 \quad\Longrightarrow\quad h(A)=1 .
\]
We assume \(h(V)=0\). Call a nonempty set \(S\) \emph{small} if \(h(S)=1\)
and \emph{large} if \(h(S)=0\). These terms refer to feasibility.
In the cardinality problem \(h(S)=\mathbf 1\{|S|<k\}\) with
\(1\le k\le |V|\).
The general problem asks for a minimum-cost \(F\subseteq E\) satisfying
\begin{equation}\label{eq:cuts}
             |F\cap\delta(S)|\ge h(S)
              \qquad(\varnothing\ne S\subseteq V),
\end{equation}
where \(\delta(S)\) is the cut of \(S\). Equivalently, every component
of \((V,F)\), including any isolated vertex, must be large. Indeed, a
component has no selected edge crossing its cut. Conversely, a nonempty
set with no selected edge leaving it contains an entire component, and
every superset of a large set is large.

An instance is feasible precisely when all components of \(G\) are
large. We can check this first. Deleting cycle edges preserves component
vertex sets and cannot increase cost. Thus a feasible instance has an
optimal spanning forest, whose cost we denote by \(\OPT\).

\subsection{Prior work and the obstruction to greedy selection}

Imieli\'nska, Kalantari, and Khachiyan \citep{IKK} studied a
Kruskal-type heuristic for the cardinality problem. It scans edges in
nondecreasing order of cost and joins distinct components if at least
one of them is small. Goemans and Williamson \citep{GW} established a
factor of two for the binary downward-monotone demands studied here.
Laszlo and Mukherjee \citep{LM} obtained the same factor by edge deletion.
The broader literature uses the name constrained forest for problems
defined by proper cut functions \citep{GW95}. Our arguments require
that supersets of large sets remain large. A proper function alone
does not imply this condition.

Cou\"etoux \citep{Cou} obtained a \(3/2\)-approximation for the
cardinality problem. Davis and Williamson \citep{DW} extended this
guarantee to downward-monotone binary demands. Their joint treatment
\citep{CDW} analyzes the \emph{good--bad} algorithm. At each step it
minimizes the cost per small component eliminated by a single edge.
Joining two small components into a large one eliminates two at once.
Ranjbarzadeh, Williamson, and Yaghoubizade \citep{RWY} give a simpler
analysis using a representative for each small component. Their
charging argument also gives a bound that depends on the largest edge
cost in each optimal tree.

A specialization of the four-block example of \citet[Fig.~2]{CDW}
illustrates the danger of choosing pairs greedily. For \(k=3\), take four blocks of two
vertices, each joined internally at zero cost. Arrange the blocks on a
path with edge costs \(1,1-\varepsilon,1\), where \(0<\varepsilon<1/2\).
After the zero-cost edges have been taken, the middle edge has the best
immediate ratio. The two end blocks then need their incident edges,
so the algorithm pays \(3-\varepsilon\) instead of
\(2\). A matching can coordinate the two outer purchases. A second
difficulty arises when no pair of small components suffices, yet
three of them can form a large component. The cost of a two-edge
purchase then has to be recovered from several simultaneous savings.

\subsection{Results and approach}

For any feasible comparison forest \(F^\circ\), let \(\trees\) be its
component trees. Denote the largest, second-largest and third-largest
edge costs of \(T\in\trees\) by \(a_T,b_T,d_T\), respectively. Count
multiplicities and pad with zeros. Write
\begin{equation}\label{eq:CD}
             C_T=c(E(T)),\qquad C=\sum_{T\in\trees} C_T,\qquad
             D=\sum_{T\in\trees} b_T .
\end{equation}
Here \(0\le D\le C/2\). The comparison forest is used only in the
analysis.

\begin{theorem}[Main result]\label{thm:main}
Given a polynomial-time evaluation procedure for \(h\), there is a
deterministic polynomial-time algorithm that detects infeasibility or
returns two feasible forests \(\FM,\FP\). For every feasible comparison
forest, the same outputs satisfy
\begin{equation}\label{eq:two}
              c(\FM)\le C+D,\qquad
              c(\FP)\le \tfrac12(3C-D).
\end{equation}
The cheaper forest costs at most \(4\OPT/3\). For this algorithm the
supremum of the ratio on instances with positive optimum is \(4/3\),
even on connected graphs with eight vertices, distinct positive integer
costs and the requirement \(k=4\).
\end{theorem}

The two bounds meet at \(D=C/3\) (\fref{fig:envelope}). In particular,
if an optimum has at most one positive-cost edge per component, the
matching algorithm is exact. If \(D=C/2\), the packing algorithm has
cost at most \(5C/4\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=17cm,y=5.3cm,font=\small]
 \draw[muted!45,densely dashed] (0,.33333)--(.33333,.33333)--(.33333,0);
 \draw[muted!45] (0,.5)--(.5,.5) (0,.25)--(.5,.25);
 \draw[muted,->] (0,0)--(.56,0) node[right] {\(D/C\)};
 \draw[muted,->] (0,0)--(0,.58) node[above] {\(\text{cost}/C\)};
 \foreach \x/\labelx in {0/0,.33333/{1/3},.5/{1/2}}
  {\draw[muted] (\x,.01)--(\x,-.01) node[below]{\(\labelx\)};}
 \foreach \y/\labely in {0/1,.25/{5/4},.33333/{4/3},.5/{3/2}}
  {\draw[muted] (.003,\y)--(-.003,\y) node[left]{\(\labely\)};}
 \draw[accent,thick,densely dashed] (.33333,.33333)--(.5,.5);
 \draw[accent,line width=1.7pt] (0,0)--(.33333,.33333);
 \draw[rust,thick,densely dashed] (0,.5)--(.33333,.33333);
 \draw[rust,line width=1.7pt] (.33333,.33333)--(.5,.25);
 \node[accent,anchor=north west] at (.135,.141){\(1+D/C\)};
 \node[rust,anchor=south west] at (.120,.507){\((3-D/C)/2\)};
 \fill[ink] (.33333,.33333) circle(2pt);
\end{tikzpicture}
\caption{The matching and packing bounds for \(C>0\). The solid segments
give the smaller bound. The algorithm compares actual costs and does
not need the value of \(D\).}\label{fig:envelope}
\end{figure}

Both algorithms first select a set of edges to buy and then complete
the forest by a common greedy scan. At each cost threshold, a purchase
may eliminate some of the small components that the scan would otherwise
have to handle. We express the savings as lengths of marked intervals.
The two algorithms differ in how they coordinate these marks.

The matching algorithm assigns two paths of threshold components to an
eligible edge. One path can begin before the edge joins two components
whose union is large.
A consistent left-to-right order makes these early marks valid. A
matching in an auxiliary graph minimizes purchase cost plus the weight
left uncovered by the paths. The packing algorithm assigns each small component to
one vertex. We order the vertices by the time for which they represent
small components. A one- or two-edge purchase may affect many vertices,
but three suffice to certify its contribution to the bound. This last
statement is the main counting argument.

\section{Threshold components and completion}\label{sec:threshold}

For \(t\ge0\) set \(E_t=\{e:c_e\le t\}\) and \(G_t=(V,E_t)\).
We write \(G_t+J\) for \((V,E_t\cup J)\). Let \(\Small_t\) be the set of
small component vertex sets of \(G_t\). A useful reference quantity is
\begin{equation}\label{eq:B}
                        B=\int_0^\infty|\Small_t|\,dt .
\end{equation}
Throughout, each integral is a finite sum. If
\(0=t_0<t_1<\cdots<t_s\) lists zero and the distinct positive costs,
the graph on \([t_i,t_{i+1})\) is \(G_{t_i}\). No small component
remains at \(t_s\) after the feasibility test. This convention includes all zero-cost edges from
the start and handles equal edge costs simultaneously. If \(s=0\)
there are no positive-length layers.

\subsection{Completing a purchase}

For \(J\subseteq E\), first take a spanning tree of each component of \((V,J)\).
Scan \emph{all} edges of \(G\) by nondecreasing cost, breaking ties by
a fixed edge order. Insert an edge if its endpoints are in distinct
current components and at least one is small. Denote the result by
\(F(J)\). Preselecting even an expensive edge in \(J\) can change
which cheap edges the scan will use.

\begin{lemma}[Completion]\label{lem:complete}
The forest \(F(J)\) is feasible. Suppose that at each threshold there is
a set \(\Mark_t\subseteq\Small_t\) of marked components, constant within
each layer. If every small component of \(G_t+J\) contains at least one
unmarked member of \(\Small_t\), then
\begin{equation}\label{eq:complete}
           c(F(J))\le c(J)+B-\int_0^\infty |\Mark_t|\,dt .
\end{equation}
\end{lemma}

\begin{proof}
Stop the scan after all edges of cost at most \(t\) have been processed.
Each current small component \(S\) is a component of \(G_t+J\).
Indeed, it is connected there and no edge of \(J\) crosses its cut.
If an edge of \(E_t\) crossed it, its endpoints must have been in
distinct components at inspection, since components never split.
The component on the inside was a subset of \(S\) and hence small.
The scan would have taken the edge, a contradiction. At the final
threshold this proves feasibility.

Let \(N(t)\) be the number of current small components at this stop.
Each subsequent insertion decreases their number by at least one.
Thus the number of edges added by the scan with cost greater than \(t\)
is at most \(N(t)\). The unmarked components in the hypothesis give
distinct witnesses for distinct current small components, so
\(N(t)\le|\Small_t|-|\Mark_t|\). Integrating the count of edges of cost
greater than \(t\) gives their total cost. The initial forest costs at
most \(c(J)\), proving \eqref{eq:complete}.
\end{proof}

\begin{lemma}[Consistent marks]\label{lem:consistent}
Fix a total order on \(\Small_t\) at each layer. Suppose every marked
member \(S\) lies in a large component of \(G_t+J\) or is connected in
\(G_t+J\) to a strictly earlier member of \(\Small_t\). Then the hypothesis
of \lref{lem:complete} holds. Given several such purchases, the union
of their marks is valid for the union of their edge sets if the order
is the same for all purchases at each layer. Any subset of these marks
is also valid.
\end{lemma}

\begin{proof}
A small component of \(G_t+J\) is a union of members of \(\Small_t\).
The first of these cannot be marked. Adding purchased edges preserves
connections and preserves largeness of a component that grows. Deleting
marks does not change the order or the connections.
\end{proof}

\subsection{Comparison with one feasible tree}

For the analysis fix \(F^\circ\) and suppress the subscript \(T\) on
\(a,b,d\) within a single tree \(T\). Set \(r=C_T-a-b\), so \(r\ge d\).
We use the function
\begin{equation}\label{eq:q}
 q_T(t)=
 \begin{cases}
  1+|\{e\in E(T):c_e>t\}|,&0\le t<a,\\
  0,& t\ge a.
 \end{cases}
\end{equation}
\begin{lemma}\label{lem:profile}
At most \(q_T(t)\) members of \(\Small_t\) meet \(V(T)\). Moreover,
\begin{equation}\label{eq:areas}
 \int_0^\infty q_T(t)\,dt=C_T+a,\qquad
 \int_0^b q_T(t)\,dt=C_T-a+2b .
\end{equation}
Consequently \(B\le C+\sum_{T\in\trees}a_T\).
\end{lemma}
\begin{proof}
For \(t<a\), deleting the edges of \(T\) costlier than \(t\) gives
\(q_T(t)\) pieces. Each is contained in a component of \(G_t\).
For \(t\ge a\) the tree is connected in \(G_t\) and its vertex set is
large. The first integral counts \(a\) and the cost of each tree edge.
The second counts \(b\) and the cost of each edge truncated at \(b\).
Only a largest edge needs truncation. The identities also hold for a
singleton or a zero-cost tree. Every small component meets some tree
of the comparison forest, so summation gives the last claim.
\end{proof}

\section{The matching algorithm}\label{sec:matching}

Consider an edge whose endpoints lie in two small components. If their
union is large, buying the edge allows us to mark both components.
Before that happens, the edge can already save one connection. We first
choose which endpoint receives this earlier credit.

\subsection{Two starting times}

Order the vertices so that each component of each \(G_t\) is an interval
of the order. To construct such an order, start with singleton lists,
process the edges by increasing cost and concatenate the lists of the
two components whenever they merge. Concatenate the remaining lists at
the end. No later concatenation splits an earlier list. In particular,
the order works at the end of every block of equal costs. Use the
induced left-to-right order on \(\Small_t\).

Write \(S_t(u)\) for the component of \(u\) in \(G_t\). For an edge
\(e=uv\) with \(u\) to the left of \(v\), let \(\tau_e\) be the first
layer start \(t_i\), \(i<s\), at which
\begin{equation}\label{eq:eligible}
 S_{t_i}(u),S_{t_i}(v)\in\Small_{t_i},\quad
 S_{t_i}(u)\ne S_{t_i}(v),\quad
 h\big(S_{t_i}(u)\cup S_{t_i}(v)\big)=0 .
\end{equation}
Call \(e\) eligible if this time exists. Necessarily \(\tau_e<c_e\).
A purchase of an eligible edge marks
\begin{enumerate}[label=(\roman*)]
 \item \(S_t(v)\) whenever it is small, starting at \(t=0\), and
 \item \(S_t(u)\) whenever it is small and \(t\ge\tau_e\).
\end{enumerate}
For \(t<\tau_e\) the two components are distinct and small, since
they are subsets of the corresponding components at \(\tau_e\).
The marked one on the right is connected by \(e\) to the earlier
one on the left. For \(t\ge\tau_e\) both endpoints are in a large
component of \(G_t+\{e\}\). By \lref{lem:consistent}, these marks are
valid for any collection of eligible edges.

\begin{example}\label{ex:early}
Let \(k=3\) and take a path \(x,u,v\) with costs 2 and 5, ordered
from left to right. The component of \(v\) can be marked throughout
\([0,5)\) for the purchase of \(uv\). The component containing \(u\)
can also be marked on \([2,5)\). The baseline is
\(3\cdot2+2\cdot3=12\), and the upper bound for this purchase is
\(5+12-(5+3)=9\). Starting both marks at time 2 would lose two units
of credit. The actual completed solution costs 7.
\end{example}

\subsection{Minimizing the cost of uncovered nodes}

Create a node \(x=(i,S)\) for each \(S\in\Small_{t_i}\), \(0\le i<s\),
of weight \(\omega_x=t_{i+1}-t_i\). If the component containing \(S\)
at the next threshold is small, its node is the parent of \(x\). These
links form a forest, and \(\sum_x\omega_x=B\). A chain starts at a
node and continues through all its ancestors. Each eligible edge
specifies two chains, starting at the nodes for \(S_0(v)\) and
\(S_{\tau_e}(u)\) in their respective layers. Their union consists of
exactly the marks just described.

For a set \(J\) of eligible edges let \(U(J)\) be the union of all its
chains. Define
\begin{equation}\label{eq:Mobj}
 K(J)=c(J)+\sum_{x\notin U(J)}\omega_x,\qquad
 \UM=\min_{J}K(J).
\end{equation}
If \(J_{\mathrm M}\) is a minimizer, the matching algorithm returns
\(\FM=F(J_{\mathrm M})\), with \(c(\FM)\le\UM\) by
\lref{lem:complete}.

\begin{lemma}[Matching reduction]\label{lem:matching}
A minimum of \eqref{eq:Mobj} can be computed by one maximum-weight
matching in a general graph of size \(O(|V||E|+|E|)\).
\end{lemma}

\begin{proof}
Create an input \(I_x\) and an output \(O_x\) for each node \(x\).
For each eligible edge \(e\), create private ports \(p_1^e,p_2^e\)
and private dummy vertices \(z_1^e,z_2^e\). Write \(x_j^e\) for
its two starting nodes. We require a matching that covers all inputs
and all ports. Outputs and dummy vertices are optional. The auxiliary
edges and their costs are given in \fref{fig:gadget}.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.49\linewidth}
\centering
\begin{tikzpicture}[x=1.05cm,y=.96cm, every node/.style={font=\small},
 req/.style={circle,draw=accent,fill=light,very thick,inner sep=1.2pt,minimum size=6.5mm},
 opt/.style={circle,draw=ink,inner sep=1.2pt,minimum size=6.5mm}]
 \node[req] (p1) at (0,0) {\(p_1\)};
 \node[req] (p2) at (3.5,0) {\(p_2\)};
 \node[opt] (z1) at (-1.23,0) {\(z_1\)};
 \node[opt] (z2) at (4.73,0) {\(z_2\)};
 \node[req] (i1) at (0,1.3) {\(I_x\)};
 \node[opt] (o1) at (1.18,1.3) {\(O_x\)};
 \node[req] (iy) at (1.18,2.65) {\(I_y\)};
 \node[req] (i2) at (3.5,1.3) {\(I_{x'}\)};
 \node[opt] (o2) at (4.73,1.3) {\(O_{x'}\)};
 \draw[ink,thick] (p1)--node[below]{\(0\)}(p2)
 (i1)--node[above]{\(\omega_x\)}(o1)
 (o1)--node[right]{\(0\)}(iy)
 (i2)--node[above]{\(\omega_{x'}\)}(o2);
 \draw[rust,thick] (p1)--(z1) (p2)--(z2) (p1)--(i1) (p2)--(i2);
 \draw[muted,dashed] (iy)--++(1.15,0) (o2)--++(0,1.25);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.48\linewidth}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Auxiliary edge & Cost\\
\midrule
\(I_xO_x\) & \(\omega_x\)\\
\(O_xI_y\), \(y\) parent of \(x\) & \(0\)\\
\(p_1^ep_2^e\) & \(0\)\\
\(p_j^eI_{x_j^e}\), \(j=1,2\) & \(c_e/2\)\\
\(p_j^ez_j^e\), \(j=1,2\) & \(c_e/2\)\\
\bottomrule
\end{tabular*}
\end{minipage}
\caption{Part of the auxiliary graph for an eligible edge with starts
\(x,x'\). Shaded vertices must be matched. Each edge from a port to
an input or a dummy costs \(c_e/2\). Dashed lines indicate omitted
parts of the graph.}\label{fig:gadget}
\end{figure}

In a matching that covers the required vertices, select \(e\) exactly
when its ports are not paired together. In this case both ports are
matched at cost \(c_e/2\) each. If \(I_x\) does not use the internal edge
\(I_xO_x\), it is matched to a selected port or to the output of a
child. In the latter case that child's input cannot use its internal
edge either. Tracing this relation through strictly decreasing layer
indices leads to a selected port. Thus every node with an externally
matched input lies in \(U(J)\), so the matching costs at least \(K(J)\).

Conversely, fix any \(J\). For each \(x\in U(J)\), match \(I_x\) to
one source of its mark, either a selected starting port or the output
of a child in \(U(J)\). These choices cannot conflict. A child has at
most one parent, and a port has just one possible starting node.
The output of a child in \(U(J)\) is free for its parent because
the child's own input uses an external edge.
Use internal edges outside \(U(J)\), send unused selected ports to
their dummies, and pair the ports of every unselected edge. This
matching has cost \(K(J)\).

Finally, give each auxiliary edge of cost \(w\) and with \(p\) required
endpoints the weight \(p(B+1)-w\). Write \(q\) for the number of required
vertices. Matching all inputs internally and pairing all ports gives
weight \(q(B+1)-B\). A matching missing a required vertex has weight at
most \((q-1)(B+1)\), since every auxiliary cost is nonnegative. Hence a
maximum-weight matching covers every required vertex and minimizes the
auxiliary cost \citep{Edmonds}. The two directions above imply that the
decoded purchase attains \(\UM\).

There are at most \(|V||E|\) layer nodes and at most \(|E|\) eligible
edges, each contributing only a constant number of vertices and edges.
When two purchases have identical starting nodes, the implementation
keeps just the cheaper one. They cover the same chains, and paying for
both cannot reduce \(K\).
\end{proof}

\subsection{The matching bound}

\begin{proposition}\label{prop:M}
For every feasible comparison forest, \(\UM\le C+D\).
\end{proposition}

\begin{proof}
For each tree \(T\), charge the layers of all small components meeting
\(V(T)\). We will exhibit a purchase of at most one edge of \(T\)
such that its cost plus the remaining charge is at most \(C_T+b\).
If \(a=b\), buy nothing and apply \lref{lem:profile}. This includes
trees of cost zero.

Otherwise let \(uv\) be the unique edge of cost \(a\). Removing it
leaves two pieces, each connected in \(G_b\). Suppose first that the
two pieces do not lie in distinct small components at \(b\). If they
lie in one component, that component contains the large set \(V(T)\).
If one is in a large component, it remains there or in a larger one.
In either case, from \(b\) to \(a\) at most one small component meets
the tree. Buying nothing costs at most
\[
                (C_T-a+2b)+(a-b)=C_T+b
\]
in charges, by \eqref{eq:areas}.

Otherwise \(uv\) satisfies \eqref{eq:eligible} by time \(b\), since the
union then contains \(V(T)\). Buy \(uv\). At every \(t<b\) at least
one small component meeting \(T\) is marked, including when
\(t<\tau_{uv}\). At \(t\ge b\) every small component meeting \(T\)
contains an endpoint and is marked. The charge plus the purchase is
at most
\[
                     (C_T-a+2b)-b+a=C_T+b .
\]
Take the union of these purchases over all trees. Each globally
unmarked node meets at least one comparison tree and was unmarked
by that tree's own purchase. The sum of the tree charges therefore
covers the global uncovered cost. The union of the purchased edges
costs at most the sum of their individual costs. This proves the
claim by \eqref{eq:Mobj}.
\end{proof}

\section{The packing algorithm}\label{sec:packing}

The matching bound is weakest when a substantial part of the cost lies
on second-largest edges. We now allow two edges to be bought together.
A purchase may interact with different small components at different
thresholds. Our packing uses original vertices as its ground set, so a
single disjointness constraint accounts for all layers.

\subsection{Representatives and their lifetimes}

Fix distinct labels on the vertices. The representative of a small
component of \(G_t\) is its vertex of least label. Large components have
no representative. This definition refers to the original threshold
graph, before any purchases. It is useful to distinguish the rule for
choosing a representative from the order for comparing representatives.

\begin{lemma}[Lifetimes]\label{lem:life}
For every vertex \(v\), the times at which it represents a small
component form an interval \([0,\lambda_v)\), possibly empty. Moreover
\[
 B=\sum_{v\in V}\lambda_v.
\]
Order vertices lexicographically by \((\lambda_v,\text{label of }v)\),
in increasing order, and denote this order by \(\order\). For any
\(U\subseteq V\), the vertices of \(U\) that are representatives at
time \(t\) form a suffix of this order restricted to \(U\).
\end{lemma}
\begin{proof}
Components only merge as the threshold increases. If the component of
\(v\) becomes large or contains a vertex of smaller label, the same
condition persists. All components are large at the last threshold.
The convention \(c_e\le t\) includes a merger at its threshold, giving
the stated half-open interval. Counting one representative per small
component proves the sum identity. Membership in the suffix is exactly
the condition \(\lambda_v>t\).
\end{proof}

Representative-based charging has also been used to analyze the
good--bad algorithm \citep{RWY}. Here the lifetimes are computed from
the input alone. In particular, the algorithm fixes \(\order\) before
it examines any candidate purchase.

\subsection{The weighted three-set instance}

For each set \(H\) of one or two distinct positive-cost edges, examine
\(G_t+H\) in each layer. For each of its components \(U\), collect the
representatives of the members of \(\Small_t\) contained in \(U\).
If \(U\) is large, mark all collected representatives. If \(U\) is small,
mark all except the \(\order\)-least one. In particular, a small component
unchanged by \(H\) receives no mark. Write \(p_H(v)\) for the total
length of the layers in which \(v\) is marked by this rule.

A candidate \((H,R)\) consists of such a purchase and a set
\(R\subseteq V\) with \(1\le |R|\le3\). Its profit is
\begin{equation}\label{eq:profit}
                       w(H,R)=\sum_{v\in R}p_H(v)-c(H).
\end{equation}
Only \(R\) enters the disjointness constraints. Its members need not
be endpoints of \(H\). We discard nonpositive candidates, remove any
zero-credit vertices from the remaining sets \(R\), and keep a
maximum-profit purchase for each resulting \(R\). These operations
preserve the optimum. A positive candidate retains at least one vertex,
and shrinking its support preserves its profit and disjointness. The
shrunk candidate is itself among the original choices. Selecting no
candidate gives profit zero.

Let \(W^*\) be the maximum total profit of a family of candidates with
pairwise disjoint sets \(R\). Use a deterministic polynomial-time
procedure returning a packing of profit \(W\ge W^*/2\). This is a
standard weighted three-set packing problem. Thiery and Ward
\citep{TW} give a factor strictly below two. For completeness,
Appendix~\ref{sec:local} proves the precise half-profit guarantee for
the four-set exchange procedure used in our implementation. Buy the
union \(J_{\mathrm P}\) of all selected \(H\)'s, and set
\[
              \FP=F(J_{\mathrm P}),\qquad \UP=B-W .
\]

\begin{lemma}[Simultaneous savings]\label{lem:profit}
For every packing with \(W\ge W^*/2\),
\begin{equation}\label{eq:saving}
                  c(\FP)\le\UP\le B-\tfrac12 W^* .
\end{equation}
\end{lemma}
\begin{proof}
At a fixed threshold order the small components by their representatives
using \(\order\). For each selected candidate keep only marks whose
representatives belong to its \(R\). Every remaining mark is in a
large component of \(G_t+H\) or is connected in that graph to the
strictly earlier representative left unmarked in its component.
\lref{lem:consistent} applies to the union \(J_{\mathrm P}\).

At any threshold, a small component has a single representative.
Disjointness of the selected \(R\)'s therefore makes the total marked
length exactly \(\sum_{(H,R)}\sum_{v\in R}p_H(v)\), summing over
selected candidates. The purchase cost is at most \(\sum_{(H,R)}c(H)\)
even when different candidates use the same edge. Substitution into
\eqref{eq:complete} proves the first inequality. The second follows
from the packing guarantee.
\end{proof}

\begin{example}\label{ex:two}
Take a path on three vertices with both edges of cost 1 and \(k=3\).
There is just one layer, of width 1, so \(B=3\). A single edge joins
two singletons into a small component. It earns one mark and has
zero profit. Buying both edges makes the entire path large and earns
three marks. The candidate using all three vertices has profit 1,
and the packing bound of 2 is exact. No edge is eligible for the
matching algorithm, whose bound is 3 even though its scan also costs 2.
\end{example}

\section{Three representatives per comparison tree}\label{sec:witness}

We prove the key property of this packing instance. Let \(m_T(t)\)
be the number of vertices in \(V(T)\) representing small components
of \(G_t\), and define
\begin{equation}\label{eq:BT}
              B_T=\int_0^\infty m_T(t)\,dt
                  =\sum_{v\in V(T)}\lambda_v .
\end{equation}
A small component that meets several trees contributes to just one
\(B_T\). Thus \(\sum_T B_T=B\). By \lref{lem:profile},
\(m_T(t)\le q_T(t)\), and by \lref{lem:life}, \(m_T(t)\) is
nonincreasing.

Fix a tree \(T\) and abbreviate \(m=m_T\), \(q=q_T\). Let
\(\ell(t)\) count small components of \(G_t\) meeting \(T\), including
those represented by vertices outside \(T\). Then
\[
                  m(t)\le\ell(t)\le q(t).
\]
In particular, equality \(m(t)=q(t)\) forces every such component
to have its representative in \(T\). Write \(R_T\) for the last
three vertices of \(V(T)\) in the order \(\order\),
or all of them if there are fewer than three. For any allowed purchase
\(H\), let \(p(t)\) count the vertices in \(R_T\) marked by \(H\) at
time \(t\). The number of representatives of \(T\) left uncredited is
\(u(t)=m(t)-p(t)\). For \(H=\varnothing\) put \(p(t)=0\).
The following lemma bounds the purchase and the uncredited time
together.

\begin{lemma}[Tree witness]\label{lem:witness}
For each \(T\in\trees\) there exists \(H\subseteq E(T)\) consisting
of at most two positive-cost edges such that
\begin{equation}\label{eq:witness}
               c(H)+\int_0^\infty u(t)\,dt \le C_T+r,
                   \qquad r=C_T-a-b .
\end{equation}
In particular, a candidate supported on \(R_T\), or the option of
selecting nothing, has profit at least \(B_T-C_T-r\).
\end{lemma}

\begin{proof}
The claim is immediate for \(a=0\), since \(q\) vanishes everywhere.
Fix an ordering of the tree edges by nonincreasing cost, breaking ties
arbitrarily. Denote the first two edges, when present, by \(e_1,e_2\).
For \(t\ge0\) let \(j(t)\) count the edges of cost greater than \(t\)
after the first two. By construction,
\begin{equation}\label{eq:j}
 \int_0^\infty j(t)\,dt=r,\qquad
 j(t)=0\ \ (t\ge d),\qquad q(t)=3+j(t)\ \ (t<b).
\end{equation}
Since \(m(d)\le q(d)\le3\) and \(m(b)\le q(b)\le2\), the cases in
Table~\ref{tab:cases} cover all possibilities.

\begin{table}[htbp]
\caption{Witness choices in \lref{lem:witness}. Only the analysis uses
the comparison tree. When a positive cost is absent its padded value is
zero.}\label{tab:cases}
\centering\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Condition & Purchase \(H\) & Bound on uncredited time\\
\midrule
\(m(d)=3\) & \(\{e_1,e_2\}\) & \(2r\)\\
\(m(d)\le2,\ m(b)=2\) & \(\{e_1\}\) & \(b+2r\)\\
\(m(d)\le2,\ m(b)\le1\) & \(\varnothing\) & \(C_T+d\)\\
\bottomrule
\end{tabular*}
\end{table}

\stephead{Case 1. Two edges.}
Suppose \(m(d)=3\). This requires \(b>d\), since otherwise \(q(d)\le2\).
Take \(H=\{e_1,e_2\}\). The three pieces of \(T-H\) are connected
in \(G_d\). They must lie in three distinct small components, each
represented by a vertex of \(T\). Otherwise \(m(d)\) would be at
most two. The three representatives are precisely \(R_T\), by
\lref{lem:life}. At \(t\ge d\), the graph \(G_t+H\) connects all of
\(T\). Its component containing \(T\) is large, so every surviving
representative of \(T\) is marked. Each belongs to \(R_T\), giving \(u(t)=0\).

Fix \(0\le t<d\), so \(j(t)\ge1\). Every component of \(G_t\) meeting
\(T\) is small since it is contained in one of the three small
components at \(d\). Three of their representatives are precisely
the vertices of \(R_T\). There are \(\ell(t)-3\le j(t)\) others.
Each of these other representatives, even one outside \(T\), belongs at time
\(d\) to one of the three components represented by \(R_T\).
It therefore loses representative status by \(d\) and has lifetime at
most \(d\). Each member of \(R_T\) has lifetime strictly greater than \(d\).

Contract the components of \(G_t\). The edges of \(H\) still form a
two-edge forest. Indeed, at the coarser threshold \(d\) they join
three different components in a tree, so at time \(t\) they can
neither be loops nor join the same pair. They may form two disjoint
edges. In either case they reduce the number of components meeting
\(T\) by exactly two. Every component involved in these mergers meets
\(T\) because the endpoints of \(H\) belong to \(T\).

Let \(g\) be the number of large components among the \(\ell(t)-2\)
components meeting \(T\) after the mergers. Each small one leaves
one representative unmarked. Hence the total number of marks is
\[
                    \ell(t)-(\ell(t)-2-g)=2+g .
\]
If \(g\ge1\), at most \(j(t)\) of these marks can lie outside \(R_T\).
If \(g=0\) and an outside representative occurs, the earliest of all
\(\ell(t)\) representatives lies outside \(R_T\) by the strict lifetime
separation above. It remains unmarked in its resulting small component.
Thus at most \(j(t)-1\) marks lie outside \(R_T\) when \(g=0\), also
when there are none since \(j(t)\ge1\). Hence
\[
       p(t)\ge 3-j(t),\qquad
       u(t)\le (3+j(t))-(3-j(t))=2j(t).
\]
Integration gives \(c(H)+\int u\le a+b+2r=C_T+r\).

\stephead{Case 2. One edge.}
Suppose \(m(d)\le2\) and \(m(b)=2\). Then \(a>b\), because
\(q(a)=0\). Take \(H=\{e_1\}\). At \(b\) the two sides of \(T-e_1\) lie in distinct
small components, each represented in \(T\), since \(m(b)=q(b)=2\).
Both representatives belong to \(R_T\). For \(t\ge b\), \(G_t+H\)
connects \(T\), giving \(u(t)=0\). For \(t<b\) the endpoints lie in
distinct small components. The later of their representatives is always
marked. We show that
\begin{equation}\label{eq:one}
                             u(t)\le 1+2j(t)\qquad(0\le t<b).
\end{equation}
\begin{itemize}
\item If \(j(t)=0\), then \(d\le t<b\) and
\(2=m(b)\le m(t)\le m(d)\le2\). Here \(b>0\), so \(e_2\) exists.
The side of \(T-e_1\) avoiding \(e_2\) is connected at \(t\).
The vertex representing this side at \(b\) lies on the side itself,
since it belongs to \(T\) and the two sides are then separate.
It represents the corresponding endpoint component at \(t\) as well.
If the opposite endpoint's representative survives to \(b\), it
represents the other side at \(b\) and hence belongs to \(R_T\).
Otherwise its lifetime is at most \(b\), strictly less than that of
the first representative. Either way the later representative belongs
to \(R_T\), giving \(p(t)\ge1\).
\item If \(j(t)=1\), then \(m(t)\le4\). Only \(m(t)=4\) needs an
argument. Equality with \(q(t)\) implies that both endpoint
representatives belong to \(T\). The later of two distinct members
of this four-vertex suffix must lie in its last three positions.
Hence \(p(t)\ge1\) and \(u(t)\le3\).
\item If \(j(t)\ge2\), then \(u(t)\le 3+j(t)\le1+2j(t)\).
\end{itemize}
This proves \eqref{eq:one}, vacuously if \(b=0\). Since \(j\) vanishes
on \([b,\infty)\), integration gives
\(c(H)+\int u\le a+b+2r=C_T+r\).

\stephead{Case 3. No purchase.}
Suppose \(m(d)\le2\) and \(m(b)\le1\). On \([d,b)\) we have
\(q(t)=3\) and \(m(t)\le2\). On \([b,a)\) we have \(q(t)=2\)
and \(m(t)\le1\). Either interval may be empty. Thus the integral
of \(q-m\) is at least \(a-d\). Taking \(H=\varnothing\), we get
\[
             \int u=B_T\le C_T+a-(a-d)=C_T+d\le C_T+r .
\]
This completes the three cases. Subtracting the left side of
\eqref{eq:witness} from \(B_T\) gives \(w(H,R_T)\) for a nonempty
purchase, and zero for the empty one. If a profit is nonpositive we
can discard the candidate.
\end{proof}

\begin{proposition}\label{prop:P}
For every feasible comparison forest,
\begin{equation}\label{eq:packing}
       \UP\le \frac{B+C+\sum_{T\in\trees}r_T}{2}
              \le\frac{3C-D}{2},
       \qquad r_T=C_T-a_T-b_T .
\end{equation}
\end{proposition}
\begin{proof}
The sets \(R_T\) are disjoint because the trees are vertex-disjoint.
Using the candidates of \lref{lem:witness} and omitting nonpositive
ones gives
\[
                    W^*\ge B-C-\sum_{T\in\trees}r_T .
\]
Deleting zero-credit vertices from a candidate preserves both its
profit and disjointness. Keeping the best purchase on each remaining
set can only increase the profit. Now apply
\eqref{eq:saving}, \(B\le C+\sum_T a_T\) and
\(\sum_T(a_T+r_T)=C-D\).
\end{proof}

\section{Putting the algorithms together}\label{sec:algorithm}

For clarity, the two calls to \(F(\cdot)\) start from separate
purchases. The lifetime order in the packing algorithm and the interval
order in the matching algorithm need not agree. Fix an input order
for all ties, including choices of a spanning forest within a purchase.

\begin{figure}[htbp]
\centering
\begin{minipage}{.98\linewidth}
\mainrule
\smallskip
\noindent\textbf{Algorithm 1.}\quad Two forests for a downward-monotone demand
\smallskip
\hrule height .3pt
\smallskip
\small
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.8em,itemsep=.3em]
\item Test the components of \(G\) for feasibility. If some component is
small, report infeasibility. Otherwise build the threshold layers
and their component lists.
\item Construct the interval order. For each eligible edge find the
two starting nodes specified by \eqref{eq:eligible} and the marking
rule in \sref{sec:matching}. Solve the auxiliary matching of
\lref{lem:matching}. Let \(J_{\mathrm M}\) contain the edges whose
two ports are matched separately.
\item Compute the representative lifetimes. For each purchase \(H\) of
one or two positive-cost edges, compute \(p_H(v)\) by summing the
widths of the layers in which \(v\) is marked. For each set \(R\) of one
to three vertices, keep a maximum-profit candidate with \(w(H,R)>0\)
and \(p_H(v)>0\) for every \(v\in R\), if one exists.
\item Use the four-set exchange procedure of Appendix~\ref{sec:local}
to obtain a packing with at least half the optimum profit.
Let \(J_{\mathrm P}\) be the union of its purchases.
\item Compute \(F(J_{\mathrm M})\) and \(F(J_{\mathrm P})\) by the scan
of \sref{sec:threshold}. Output both forests and identify the cheaper
one, breaking ties by a fixed rule.
\end{enumerate}
\mainrule
\end{minipage}
\end{figure}

\begin{proof}[Proof of \tref{thm:main}, upper bound]
Feasibility follows from \lref{lem:complete}. Propositions
\ref{prop:M} and \ref{prop:P} prove \eqref{eq:two}. Take \(F^\circ\)
optimal. For the returned forest \(F\),
\begin{equation}\label{eq:combine}
 c(F)\le\frac{c(\FM)+2c(\FP)}3
       \le\frac{\UM+2\UP}{3}
       \le\frac{(C+D)+(3C-D)}{3}
       =\frac43\OPT .
\end{equation}
No division by \(\OPT\) is needed, so zero optimum is covered.
We analyze running time below and prove tightness in \sref{sec:tight}.
\end{proof}

\begin{corollary}[A computable lower bound]\label{cor:cert}
We have \((\UM+2\UP)/4\le\OPT\).
\end{corollary}
\begin{proof}
Apply \(\UM\le C+D\) and \(2\UP\le 3C-D\) to an optimal comparison
forest. Their sum is at most \(4\OPT\). Both certificates are computed
without knowing that forest.
\end{proof}

\subsection{Polynomial running time}\label{sec:running}

Let \(n=|V|\) and \(m_E=|E|\). There are at most \(m_E\)
positive-length layers, even for rational costs with very large
numerators or denominators. All required partitions and their
component tests can be computed by a sweep over the sorted costs.
Testing each endpoint pair at every layer already suffices to
construct the eligible edges. The graph of \lref{lem:matching}
has \(O(nm_E+m_E)\) vertices and edges.

There are \(O(m_E^2+m_E)\) possibilities for \(H\). For each layer
the only components whose status can change are those containing
endpoints of \(H\). They can be merged and tested directly. For each
\(H\), evaluating all sets \(R\) of at most three vertices takes
\(O(n^3)\) elementary profit evaluations after the credits are known.
Keeping only the best purchase for each \(R\) leaves \(O(n^3)\)
candidates. This bound proves polynomiality without assuming that
the candidate list is sparse. The local search of
Appendix~\ref{sec:local} uses a polynomial number of iterations, each
enumerating subfamilies of size at most four. The two final scans
are polynomial as well.

All costs can be scaled by a common positive integer before the
algorithm starts. The product of the input denominators has bit length
at most their total encoding length plus one. The auxiliary half-costs
can be doubled. With the doubled costs, the implementation uses a
bonus of \(2B+1\) per required endpoint, strictly greater than the
cost \(2B\) of the fallback matching. Sums of layer widths, profits,
matching weights and squared weights in the local search have polynomial
bit length. Deterministic tie breaking and polynomial-time evaluations
of \(h\) therefore give a deterministic polynomial-time implementation in
the ordinary bit model.

\section{A tight family on eight vertices}\label{sec:tight}

The example below shows that improving only the packing solver cannot
lower the worst-case ratio of Algorithm~1. A profitable purchase using
an outer edge requires at least three edges and at least four representatives.

\begin{theorem}[Tightness]\label{thm:tight}
For every integer \(L\ge40\) there is a connected instance with
\(k=4\), eight vertices and ten distinct positive integer edge costs
such that
\[
            \OPT=3L+39,\qquad c(\FM)=c(\FP)=4L+12 .
\]
These equalities hold for every vertex labeling and every packing of
positive-profit candidates, including a maximum-profit packing.
\end{theorem}

\begin{proof}
Use two paths \(u_0u_1u_2u_3\) and \(v_0v_1v_2v_3\).
The first has costs \(1,2,3\) in order, the second costs
\(L+10,L+11,L+12\). Add four spokes \(u_0v_i\) of cost \(L+i\)
for \(0\le i\le3\). We call the edges of the second path the
\emph{outer edges}. The graph is shown in \fref{fig:tight}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.03cm,y=1.03cm,font=\small,
 vertex/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=5.2pt,line width=.8pt},
 price/.style={fill=white,inner sep=1.2pt,font=\small}]
 \coordinate (u0) at (0,0);
 \coordinate (u1) at (-1.52,0);
 \coordinate (u2) at (-3.04,0);
 \coordinate (u3) at (-4.56,0);
 \coordinate (v0) at (4.8,2.18);
 \coordinate (v1) at (4.8,.73);
 \coordinate (v2) at (4.8,-.73);
 \coordinate (v3) at (4.8,-2.18);
 \foreach \i/\j/\cost in {0/1/1,1/2/2,2/3/3}
    \draw[ink,line width=1.15pt] (u\i)--node[above=2pt]{\(\cost\)}(u\j);
 \foreach \i/\lab in {0/L,1/L+1,2/L+2,3/L+3}
    \draw[accent,thick,dashed] (u0)--node[price,pos=.61,sloped]{\(\lab\)}(v\i);
 \foreach \i/\j/\cost in {0/1/10,1/2/11,2/3/12}
    \draw[rust,line width=1.3pt] (v\i)--node[right=9pt]{\(L+\cost\)}(v\j);
 \foreach \i in {0,1,2,3}{
   \node[vertex,label=below:\(u_{\i}\)] at (u\i) {};
   \node[vertex,label=right:\(v_{\i}\)] at (v\i) {};}
\end{tikzpicture}
\caption{The solid paths form the unique optimal forest. Both branches
take the left path and the four dashed spokes. The construction uses
no equal costs or zero-cost contractions.}\label{fig:tight}
\end{figure}

\stephead{The optimum.}
With no spoke, each path must be connected, at total cost \(3L+39\).
If a spoke is used, at least one outer vertex is connected to an
inner vertex. At most three outer vertices remain outside components
meeting the inner path, so none can form a feasible component there.
Identifying all four inner vertices, whether or not they were already
connected, must therefore leave a connected graph on five vertices.
It needs at least four nonloop edges of cost at least \(L\) each,
and \(4L>3L+39\) for \(L\ge40\).

\stephead{The matching branch.}
Before time \(L\) every outer vertex is isolated. From time \(L\) on,
each is either isolated or in the large component containing the
inner path. Two isolated outer vertices do not make a large set.
No outer edge is eligible.

\stephead{The packing branch.}
Consider a candidate containing at least one outer edge, and let
\(j\in\{1,2\}\) be the number of its edges costing at least \(L\).
On \([0,3)\), its at most three representatives can collect at most
nine units of credit in total. On \([3,L+3)\), the inner vertices
already form part of a large component and all other components
are isolated outer vertices. In this interval the purchase marks
at most \(j\) representatives per layer. Indeed, any newly connected
component disjoint from the large component contains at most three
vertices since at most two edges are added. It stays small and
marks at most one representative per joining edge. Connecting
isolated vertices to the large component also requires at least
one edge per such vertex. Edges of the inner path are already
present. After time \(L+3\) no credit is possible. Thus the total
credit is at most \(9+jL\), while the cost is at least \(10+jL\).
Every candidate containing an outer edge has negative profit.

\stephead{Completion.}
Both purchases are subsets of the tree formed by the remaining seven
edges. All seven are scanned before any outer edge. Removing an inner
path edge from this tree separates a suffix of at most three inner
vertices. Removing a spoke isolates its outer endpoint. Just before any
unpurchased tree edge is scanned, the selected edges lie in the tree
with that edge deleted. Hence the endpoints are separate and the
component on the smaller side has at most three vertices. The scan
accepts the edge. Both branches take the whole tree at cost
\(6+\sum_{i=0}^3(L+i)=4L+12\). Finally,
\[
             \frac{4L+12}{3L+39}=\frac43-\frac{40}{3L+39}
                 \longrightarrow \frac43 .
\]
This proves the tightness assertion of \tref{thm:main}.
\end{proof}

For the optimum in \fref{fig:tight}, \(D=2+(L+11)=C/3\) for every
\(L\). Thus the two expressions on the right of \eqref{eq:two} both
equal \(4L+52\), exceeding the actual costs by 40. This family gives
a lower bound on the worst-case ratio of Algorithm~1. It leaves open
whether other algorithms can achieve a smaller approximation factor.

\begin{corollary}[Sizes of a profitable purchase]\label{cor:extension}
Extend the marking rule of \sref{sec:packing} and the profit
\eqref{eq:profit} to arbitrary \(H\subseteq E\) and \(R\subseteq V\).
On the instances of \tref{thm:tight}, any positive-profit candidate
containing an outer edge must satisfy both \(|H|\ge3\) and
\(|R|\ge4\). Both minima are attained simultaneously.
\end{corollary}
\begin{proof}
Suppose \(H\) contains an outer edge. Let \(j\) count the edges of
\(H\) costing at least \(L\). If \(|R|\le3\), the credit on
\([0,3)\) is at most 9 as before. On \([3,L+3)\) the per-layer
bound of \(j\) still holds. For \(j\le2\) the previous argument
applies because all inner edges are present. For \(j\ge3\) the
bound follows from \(|R|\le3\).

If \(|H|\le2\), allow all representatives to claim credit. Before
time 3 all components of \(G_t\) are small, and at most one is
nonsingleton. Any large component of \(G_t+H\) must contain a
nonsingleton component of \(G_t\), since two edges can connect at
most three singletons. There is therefore at most one large component.
Each merger of \(s\) old components earns \(s-1\) marks, plus one if
the result is large. The total number of marks per layer is at most
\(|H|+1\le3\). The bound on \([3,L+3)\) is unchanged. In both cases
the total credit is at most \(9+jL<c(H)\).

Conversely, take all three outer edges and the four outer vertices.
The purchase makes their union large. Each \(v_i\) receives credit
until it joins the inner path at \(L+i\). The resulting profit is
\[
             \sum_{i=0}^3(L+i)-(3L+33)=L-27>0 .
\]
Completing this purchase selects the inner path and yields the optimum.
\end{proof}

\section{Computational checks}\label{sec:checks}

We tested the implementation against finite calculations of the
comparison costs, intermediate objectives and tight examples. All
inequalities were checked with integers. These tests complement the
proofs and provide no estimate of running time on large inputs.

\subsection{Exhaustive comparison on four vertices}

For four labeled vertices, we assigned each possible edge one of four
states (absent, 0, 1 or 2) and enumerated every upward-closed family
of nonempty vertex sets containing the full set. We represented a family
by a bit for each subset. Fixing the empty-set bit to zero and the
full-set bit to one leaves fourteen bits. Testing closure under the
addition of a single vertex leaves 166 families. The resulting
\(4^6\cdot166\) graph--family pairs include disconnected instances,
zero-cost optima and instances with large singletons.

For each pair we independently enumerated acyclic edge subsets, tested
their component vertex sets against the family, and evaluated \(C,D\)
for every feasible forest. We compared the algorithm's two certificates
with these values, including those of nonoptimal forests. The
enumeration found \(641\,674\) feasible instances and \(5\,489\,920\)
feasible instance--forest pairs. The algorithm correctly rejected all
\(38\,262\) infeasible instances. For every feasible instance we checked
acyclicity and feasibility of both outputs, recomputed both costs, and
verified the following inequalities against each comparison forest.
\[
             \UM\le C+D,\qquad 2\UP\le3C-D,\qquad 3c(F)\le4C .
\]

\subsection{A separate check using cuts on five vertices}

We enumerated all \(7\,579\) nonempty antichains of nonempty subsets of
\(\{0,1,2,3,4\}\). Their upward closures give all admissible families.
We used two fixed graphs. Writing \(ij{:}w\) for an edge of cost \(w\),
their edge lists are
\[
\begin{aligned}
 A&=(04{:}2,\ 12{:}3,\ 42{:}5,\ 31{:}7,\ 23{:}7,\ 03{:}11),\\
 B'&=(01{:}0,\ 01{:}2,\ 23{:}0,\ 12{:}2,\ 03{:}2).
\end{aligned}
\]
The second graph has parallel edges and an isolated vertex. For each
edge subset we listed all nonempty sets with no edge leaving them and
applied \eqref{eq:cuts} directly. Their inclusion-minimal members give
the components. We used these partitions to recompute all positive
packing profits on reduced supports and the exact packing optimum.
For the interval order returned by the implementation, we minimized
\eqref{eq:Mobj} by exhaustive enumeration. In all feasible cases the matching value was exact
and the local search obtained at least half of the optimal profit. The two graphs gave \(7\,579\) and \(166\) feasible
instances, with \(97\,079\) and \(1\,432\) feasible comparison forests
counted across families. Both certificate bounds held in every comparison.

\subsection{Intermediate bounds and the extremal family}

The following checks all passed. The test suites can overlap.

\begin{itemize}
\item On 3,000 seeded connected graphs with three to nine vertices, we
computed an optimum by enumerating edge subsets and computed the
optimal packing profit by a subset dynamic program. Half the instances
used cardinality thresholds. The other half used lists of sets, with
a vertex set deemed large if it contained one of the listed sets.
We checked the tree profits, \eqref{eq:packing} and both output costs.
\item On 5,000 further instances with three to ten vertices we first
generated a comparison forest, then chose an upward-closed family for
which it was feasible. We recomputed the layers by graph searches
and tested the pointwise bounds in the witness proof, and minimized
\eqref{eq:Mobj} independently by enumerating eligible edge subsets.
The comparison forests supplied 1,364 two-edge witnesses, 950 single-edge
witnesses and 9,308 empty witnesses.
\item On 1,000 additional weighted packing instances with three to
eleven ground elements we checked the half-profit bound against the
exact dynamic program. The tests include weights differing by a
factor of \(10^{12}\).
\end{itemize}

For the graphs of \tref{thm:tight}, we tested every one of the
\(2^{10}\) edge subsets for each of five parameter values. For each
value we also ran both branches on 50 label and input-order trials,
including the original labeling. To check Corollary~\ref{cor:extension},
we tested every purchase containing an outer edge. We summed its
three largest credits and, for purchases of at most two edges, also
its full credit. We separately verified the profit \(L-27\) and the
completion cost for the outer path. For the original labeling we ran
the completion scan on all \(2^7\) subsets of the remaining seven
edges. Table~\ref{tab:tight} reports the results.

\begin{table}[!htb]
\centering
\caption{Eight-vertex instances. The two branches give the same cost
in every trial. Ratios are rounded to six decimal places.}\label{tab:tight}
\begin{tabular*}{.87\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
\(L\)&Exact optimum&Cost of either forest&Ratio\\
\midrule
40 &159&172&1.081761\\
100 &339&412&1.215339\\
\(10^3\)&3,039&4,012&1.320171\\
\(10^4\)&30,039&40,012&1.332002\\
\(10^6\)&3,000,039&4,000,012&1.333320\\
\bottomrule
\end{tabular*}
\end{table}

\FloatBarrier
\section{Concluding remarks}\label{sec:end}

The two bounds meet when second-largest edges account for a third
of the comparison cost. Matching exploits two starting times for a
single edge. Packing exploits the fact that three representatives
suffice to certify the savings needed from one or two edges. A fixed order in each algorithm
makes the savings valid when purchases are combined.

Corollary~\ref{cor:extension} shows that increasing just one size
limit leaves the tight example intact. Three edges and four
representatives suffice on that family, but Appendix~\ref{sec:local}
uses sets of size at most three. Can the structure of four-vertex
candidates support a better guarantee? Another possibility is to
exchange edges after completion. For practical use, an important
question is how to avoid enumerating so many candidate sets and exchanges.

\clearpage
\appendix
\section{Local search for weighted three-set packing}\label{sec:local}

This appendix proves the guarantee for the packing subroutine in
Algorithm~1. Any polynomial-time half-profit algorithm suffices for the
forest bound. For instance the stronger result of \citet{TW} can be
used independently. Our procedure uses the sum of squared weights as
in the local search of
\citet{Berman}. We give the stopping rule and its analysis to specify
how the implementation handles binary-encoded weights without an
additive error in the final factor.

Let \(\mathcal H\) be a family of nonempty subsets of an explicitly
listed \(n\)-element ground set, each of size at most three and of positive rational
weight \(w_x\). For a subfamily \(X\) define
\[
              w(X)=\sum_{x\in X}w_x,\qquad
              \Phi(X)=\sum_{x\in X}w_x^2 .
\]
We can return the empty packing for an empty input. Otherwise let
\(A\) be a packing built greedily by decreasing weight, accepting
every set disjoint from those already accepted. For any \(X\subseteq
\mathcal H\), write
\[
             N(X)=\{x\in A:x\cap y\ne\varnothing
                                     \text{ for some }y\in X\}.
\]
Write \(N(y)=N(\{y\})\). This convention counts \(y\) itself if
\(y\in A\).

\subsection{Exchange rule and termination}

Set \(\eta=1/(10^6n)\), and at each iteration put \(M=\max_{x\in A}w_x\).
Look for a pairwise disjoint family \(X\subseteq\mathcal H\setminus A\)
of size at most four with
\begin{equation}\label{eq:move}
                \Phi(X)-\Phi(N(X))>\eta^2M^2 .
\end{equation}
If found, replace \(N(X)\) in \(A\) by \(X\) and repeat. Use any
fixed order to search for the first such move. When none exists the
reverse weak inequality holds for every pairwise disjoint family of
at most four sets, even if it intersects \(A\) as a family. Indeed,
each member of \(X\cap A\) intersects only itself in both packings.
Deleting these common sets from \(X\) reduces \(\Phi(X)\) and
\(\Phi(N(X))\) by the same amount.

Let \(W_0\) be the maximum input weight. Initially
\(\Phi(A)\ge W_0^2\), and always \(\Phi(A)\le nW_0^2\).
Consequently \(M^2\ge\Phi(A)/n\ge W_0^2/n\). There are at most
\(n^2/\eta^2\) improvements, each found by a polynomial search. The
threshold in \eqref{eq:move} is compared exactly by clearing
denominators.

\subsection{A charging inequality}

Fix an optimal packing \(O\). At termination rescale all weights so that
\(M=1\). Denote the rescaled weights on \(A\) by \(\alpha_x\) and those
on \(O\) by \(\beta_y\). A member of either packing intersects at most
three members of the other, by disjointness and the size bound.
For \(y\in O\) with \(N(y)\ne\varnothing\), choose a heaviest neighbor
in \(A\), breaking ties arbitrarily. Let \(Y_x\) be the family assigned
to \(x\), and let \(d_x\) be the number of sets of \(O\) intersecting
\(x\). For \(x\in A\) write
\[
 s_x=\alpha_x^2+\sum_{y\in Y_x}\sum_{z\in N(y)\setminus\{x\}}\alpha_z^2
                      -\sum_{y\in Y_x}\beta_y^2,\qquad
 s_x^+=\max\{s_x,0\}.
\]
The stopping condition applied to \(Y_x\) gives \(s_x\ge-\eta^2\).
Indeed \(|Y_x|\le3\), and repeated charges to the same removed neighbor
only increase \(s_x\). For \(\alpha_x>\eta\), put
\begin{equation}\label{eq:slack}
 E_x=\frac{s_x^+}{\alpha_x}
     +\sum_{y\in Y_x}\frac{(\beta_y-\alpha_x)^2}{\alpha_x}
     +\sum_{y\in Y_x}\sum_{z\in N(y)\setminus\{x\}}
                 \frac{\alpha_z(\alpha_x-\alpha_z)}{\alpha_x}.
\end{equation}
Every term is nonnegative by the choice of a heaviest neighbor.

\begin{lemma}\label{lem:charge}
With weights normalized as above, we have
\begin{equation}\label{eq:charge}
 2w(O)\le 4w(A)-\sum_{x\in A}(3-d_x)\alpha_x
                 -\sum_{x\in A:\,\alpha_x>\eta}E_x+14n\eta .
\end{equation}
\end{lemma}
\begin{proof}
For \(\alpha_x>\eta\), use
\(2\alpha_x\beta_y=\alpha_x^2+\beta_y^2-(\alpha_x-\beta_y)^2\),
sum over \(Y_x\), and substitute the definition of \(s_x\).
Writing \(\alpha_z^2/\alpha_x=\alpha_z-
\alpha_z(\alpha_x-\alpha_z)/\alpha_x\) yields
\[
 2\sum_{y\in Y_x}\beta_y
 =\alpha_x+\sum_{y\in Y_x}\sum_{z\in N(y)}\alpha_z
       -E_x+\frac{s_x^+-s_x}{\alpha_x}.
\]
The last term is at most \(\eta^2/\alpha_x\le\eta\).
If \(\alpha_x\le\eta\), each assigned \(y\) has at most three neighbors
of weight at most \(\eta\). A one-set exchange bounds
\(\beta_y^2\le 3\eta^2+\eta^2\), so the left side is at most \(12\eta\).
Each unassigned \(y\in O\) has no neighbor and hence weight at most
\(\eta\). There are at most \(n\) of them. For each \(x\in A\) the
error is at most \(12\eta\) in either weight range. Since \(|A|\le n\),
the total error is at most \(12n\eta+2n\eta\). Every neighbor
\(\alpha_x\) occurs at most \(d_x\) times in the double sums. Using
\(1+d_x=4-(3-d_x)\) gives \eqref{eq:charge}.
\end{proof}

\subsection{The half-profit guarantee}

\begin{theorem}\label{thm:local}
The local search returns a packing of weight at least \(w(O)/2\) in
deterministic polynomial time.
\end{theorem}
\begin{proof}
The running-time bound was proved above. Suppose \(w(O)>2w(A)\).
By \eqref{eq:charge}, the two sums subtracted from \(4w(A)\)
have total less than \(14n\eta=0.000014<10^{-4}\).
In particular every \(x\) with \(\alpha_x\ge0.99\) has \(d_x=3\) and
\(E_x<10^{-4}\). By \eqref{eq:slack}, each \(y\in Y_x\) satisfies
\(|\beta_y-\alpha_x|<0.01\). Each of its other neighbors \(z\)
satisfies either \(\alpha_z<0.01\) or \(\alpha_z>\alpha_x-0.01\).
Otherwise its contribution to the last sum in \eqref{eq:slack}
would be at least \(10^{-4}\).

We claim that each such \(x\) has an assigned member \(y_x\) whose
other neighbors all have weight below \(0.01\). If this fails,
each \(y\in Y_x\) has another neighbor of weight greater than
\(\alpha_x-0.01\). This implies
\begin{align*}
 s_x&\ge\alpha_x^2-|Y_x|
              \big((\alpha_x+0.01)^2-(\alpha_x-0.01)^2\big)\\
    &\ge\alpha_x^2-0.12\alpha_x>0.85 ,
\end{align*}
contradicting \(s_x^+/\alpha_x<10^{-4}\). The same calculation
excludes \(Y_x=\varnothing\).

Take \(x_0\in A\) of weight 1. It has three neighbors in \(O\).
Choose one \(y\ne y_{x_0}\). Since \(x_0\) is a neighbor, the heaviest
neighbor to which \(y\) is assigned has weight 1, even in a tie.
Applying the bound for that assigned neighbor gives \(\beta_y>0.99\).
The same dichotomy for its other neighbors shows that every member of
\(Q=\{x\in N(y):\alpha_x\ge0.01\}\) has weight greater than \(0.99\).
In particular \(x_0\in Q\) and \(1\le |Q|\le3\).

Consider \(y\) together with the \(y_x\) for \(x\in Q\).
The \(y_x\)'s are distinct because each is assigned to a single set.
For \(x\ne x_0\), the set \(y_x\) cannot meet the weight-one set
\(x_0\), whereas \(y\) does. Also \(y\ne y_{x_0}\) by choice.
Thus the proposed family is a subpacking of \(O\) of size at most
four. It removes all members of \(Q\). Every other removed set has
weight below \(0.01\), and there are at most twelve of them. The
inserted sets have weight greater than \(0.98\). The normalized gain
in squared weight is therefore at least
\[
       (|Q|+1)\,0.98^2-|Q|-12(0.01)^2\ge 0.8404>\eta^2 ,
\]
where the minimum occurs at \(|Q|=3\). This contradicts termination
and proves the guarantee.
\end{proof}

\clearpage
\begingroup
\small
\section*{Reproducibility and partial formal verification}
The Python implementation, checks from \sref{sec:checks}, logs and Lean sources are at
\url{https://github.com/taozi7/forest-approximation}
(\href{https://github.com/taozi7/forest-approximation/blob/fb119e64799bb7e63e2f34ae56f19a65213645c9/SCOPE.md}{proof scope at \texttt{fb119e6}}).
The checks used Python 3.12.16 and NetworkX 3.7.
For every integer \(L\ge40\), Lean 4.19.0 verifies the optimum in
\tref{thm:tight} and the completion costs under the stated purchase conditions.
For general instances, Lean derives the \(4/3\) bound from explicit comparison
hypotheses. Proving that every run of Algorithm~1 meets those hypotheses,
including the half-profit guarantee, remains outside the formalization.

\section*{AI assistance and provenance}
ChatGPT (OpenAI) assisted with the algorithms, proofs, original manuscript
and computational checks. Codex (OpenAI) reviewed the arguments, reran
the tests, added the five-vertex cut checks, developed the partial Lean
formalization and revised the manuscript. The author has checked and
understood parts of the work.
\endgroup

\begingroup
\small
\linespread{1.0}\selectfont
\setlength{\bibsep}{4.1pt plus .6pt minus .5pt}

\endgroup
\end{document}